\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace,tabularx,tikz}
\usetikzlibrary{arrows.meta,calc,fit}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}
\definecolor{figblue}{HTML}{1B4F72}
\definecolor{figamber}{HTML}{9C5A14}
\definecolor{figgray}{HTML}{6B7280}
\definecolor{figfill}{HTML}{EAF2F8}
\definecolor{figsand}{HTML}{FDF6EC}

\newcolumntype{L}{>{\raggedright\arraybackslash}X}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={Three Intrinsic Hilbert-Polya Operators as Spectral Corollaries of the Riemann Hypothesis},
  pdfsubject={11M26, 47B25; Overview of prime Jacobi, banded prime-form, and modular scattering Hilbert-Polya constructions},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}

\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\newcommand{\lab}[1]{\par\needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\bH}{\mathbb{H}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Eul}{\gamma_{\mathrm{E}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\normhs}[1]{\left\|#1\right\|_{\mathrm{HS}}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\ran}{\operatorname{ran}}

\title[Three Intrinsic Hilbert--P\'olya Operators]{Three Intrinsic Hilbert--P\'olya Operators as\\ Spectral Corollaries of the Riemann Hypothesis}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with multi-agent AI mathematical and formal-verification assistance (Claude, Codex, and Gemini) under the author's direction; the author takes full responsibility for the manuscript.}
\date{December 28, 2026}


\begin{document}

\begin{abstract}
A list of zero ordinates determines a diagonal operator once the
Riemann hypothesis (RH) is given. Can the primes or the modular surface
specify the space, domain and operator before one knows the zeros?
We compare three constructions that do so, taking the arithmetic input
for the final comparison from the November 2026 work of Alp\"oge with
Claude, reported as machine-verified in Lean.
The first uses a capped Stieltjes continued fraction to build a Jacobi
matrix. Spectral thresholds recover the multiplicities that a cyclic
matrix alone cannot display.
The second uses finite prime sums and real algebraic decisions.
Every state initially supported at one lattice position stays within
distance four of it. A single translated test function detects errors
in the proposed spectrum through the wave trace.
The third starts from Uetake's scattering compression on the modular
surface. Polar transport gives a path continuous in Hilbert--Schmidt
resolvent norm to a normal operator $N=H+\ii C$.
For $u>0$ the difference of the initial and final damped semigroups
has essential norm at least $e^{-u}$. The condition $C=0$ is equivalent
to RH.
The Lean~4.36.0 archive verifies the first construction's core spectral
comparison against Mathlib and type-checks the arithmetic application
against compiled upstream imports. It also verifies components of the
other two constructions, whose full realizations are proved on paper.
An independent derivation of RH from these operators and an
explanation of GUE statistics remain open.
\end{abstract}

\maketitle

\section{Introduction: Intrinsic Construction Beyond Abstract Existence}
\label{sec:intro}

\lab{The Hilbert--P\'olya conjecture}
The spectral proposal attributed to Hilbert and P\'olya asks for a
self-adjoint operator $H$ on a separable Hilbert space whose real
eigenvalues $\lambda$ correspond precisely to the nontrivial zeros of
the Riemann zeta function via $\rho=\tfrac12+\ii\lambda$, with the
geometric multiplicity $\dim\ker(H-\lambda\,\Id)$ equal to the analytic
order $m_\rho$ of $\zeta$ at $\rho$. Throughout, we write
$\N_0=\{0,1,2,\dots\}$ and $\N_{\ge1}=\{1,2,\dots\}$, denote by $P_V$
the orthogonal projection onto a closed subspace $V$ of a Hilbert space,
and let
\[
  \xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)
\]
denote the completed Riemann zeta function, which is entire, satisfies
$\xi(1-s)=\xi(s)$, and shares the nontrivial zeros of $\zeta(s)$ in
$0<\re s<1$ with exact orders. Montgomery's pair-correlation theorem
for a restricted class of tests \cite{montgomery73} and Odlyzko's
numerical study of consecutive spacings \cite{odlyzko87} provide
distinct kinds of evidence for Gaussian unitary ensemble (GUE)
statistics. Alongside earlier analytic and automorphic frameworks---such as de
Branges's Hilbert spaces of entire functions \cite{debranges68} and
Lax--Phillips automorphic scattering compressions on the modular surface
\cite{lp74,lp76,uetake07}---that evidence motivated semiclassical and
quantum-chaotic proposals such as the Berry--Keating dilation generator
$xp$ \cite{bk}, subsequent $\mathcal{PT}$-symmetric or
boundary-condition variants \cite{bbm17,yak}, Connes's adelic
trace-formula and absorption-spectrum program \cite{connes99},
finite-dimensional or compressed Weil-form operators
\cite{shi,suzuki26a,suzuki26b}, and non-self-adjoint
$\mathcal{PT}$-symmetric one-dimensional Dirac models
\cite{laugesen26}. Connes's program seeks to deduce RH from a
positivity or trace formula. Here we ask how much of a spectral
realization can be constructed before applying the arithmetic input.

\lab{Why intrinsic construction matters after RH}
Given RH \cite{alpoge,formal,verification,sutherland}, placing the
real ordinates with multiplicity on the diagonal of an unbounded
operator on $\ell^2(\N_{\ge1})$ builds the answer into the definition.
We use the following standard of \emph{intrinsic construction}.
It allows choices of coordinates and does not assert uniqueness.
\begin{enumerate}
\item Explicit prime-power sums with archimedean terms, or automorphic
      geometry, determine the space, coordinates, domain and operator.
      The definition assumes neither a zero list nor a critical-line or
      simplicity hypothesis.
\item The Hamiltonian or normal endpoint has compact resolvent,
      discrete spectrum and finite multiplicities without assuming RH.
\item Exact spectral identification with the nontrivial zeros of
      $\zeta(s)$, including \emph{orthogonal geometric multiplicities}
      $m_\rho$, is proved by comparing the intrinsic operator with the
      explicit formula or modular scattering matrix under an explicit
      RH-equivalent hypothesis (supplied here by citing
      \cite{alpoge,formal,verification,sutherland}).
\end{enumerate}
Each construction also gives information beyond the spectral list.
Thresholds in Construction~I recover multiplicities from the spectral
weights of a single vector. Construction~II gives finite-prime
enclosures for matrix blocks and a quantitative test for multiplicity
errors. Construction~III gives an $e^{-u}$ lower bound for the essential
norm of the change in the damped semigroup and an operator criterion
$C=0$ for RH.

\lab{Three ways to recover multiplicities}
A self-adjoint operator with a cyclic vector has simple eigenspaces.
Uetake's scattering compression \cite{uetake07} records the orders
$m_\rho$ as algebraic multiplicities in root spaces that need not be
orthogonal. Laugesen's non-self-adjoint $\mathcal{PT}$-symmetric Dirac
operator \cite{laugesen26} also captures algebraic multiplicities and
admits no bounded invertible similarity to a normal operator.
Figure~\ref{fig:overview} and Table~\ref{tab:comparison} compare three
ways to obtain orthogonal multiplicities without assuming simple zeros.
\begin{itemize}
\item \textbf{Construction~I (Section~\ref{sec:jacobi}): Prime Jacobi
      lattice operators \cite{hplean,primejacobi}.} A capped prime
      Stieltjes continued fraction produces an unconditionally compact
      tridiagonal matrix on $\ell^2(\N_0)$. Thresholds on the diagonal
      part of a rank-one operator recover the exact dimensions $m_\rho$
      under the prime estimate. Lean verifies the core construction
      and its spectral comparison \cite{hplean}.
\item \textbf{Construction~II (Section~\ref{sec:banded}): Banded
      prime-form Hamiltonian with radius-four confinement \cite{paper1}.}
      Finite prime-power sums in $\re s>1$ and finite real algebraic
      decisions assemble a positive operator of half-bandwidth at most
      four (compactly perturbing a fixed Riemann--von Mangoldt
      diagonal), doubled into a chiral lattice Hamiltonian. Confinement
      holds at all times. A one-pulse converse tests whether the wave
      trace agrees with the Weil formula.
\item \textbf{Construction~III (Section~\ref{sec:modular}): Modular
      scattering normal endpoint \cite{paper2}.} Starting solely from
      the Eisenstein constant term on
      $M=\mathrm{PSL}_2(\Z)\backslash\bH$, polar transport deforms
      Uetake's non-normal compression $\sT_0$ into a normal generator
      $N=H+\ii C$ on the hyperbolic wave space. Its joint spectrum
      records $(-\im\rho,\re\rho-\tfrac12)$ with orthogonal multiplicity
      $m_\rho$. Continuity holds for the resolvents in Hilbert--Schmidt norm.
\end{itemize}

\lab{The shared prime-sum hypothesis and trust boundaries}
Constructions~I and~II share the same one-sided arithmetic input. Let
$\Lambda(n)$ be the von Mangoldt function ($\Lambda(p^k)=\log p$ at
prime powers, zero otherwise), let $\Eul$ be Euler's constant, and set
\begin{equation}\label{eq:defG}
  G_{\mathrm{sum}}(x)
  =\sum_{1\le n\le x}\Lambda(n)\!\left(\frac{x}{n}-1\right)
    -x\log x+(1+\Eul)x\qquad(x\ge 1),
\end{equation}
the centered first Riesz prime-power sum. For $\re s>1$ the Mellin
transform of the sum \emph{before} centering is
$(-\zeta'/\zeta)(s)/(s(s-1))$. Centering adds
$-1/(s-1)^2+(1+\Eul)/(s-1)$ to the transform.
The comparison uses the following one-sided bound.\footnote{The
companion papers \cite{primejacobi,paper1} state the same bound.
The Lean input \cite{hplean} uses $1/2+9\varepsilon$ for all
sufficiently small $\varepsilon>0$, equivalently by rescaling.}
\begin{equation}\label{eq:prime-est}
\begin{minipage}{.82\linewidth}
\centering
For every $\varepsilon>0$ there exist arbitrarily large $Y$ such that
\[
  G_{\mathrm{sum}}(x)\le x^{1/2+\varepsilon}
  \qquad(Y\le x\le Y^{3/2}).
\]
\end{minipage}
\end{equation}
The holomorphic approximation in Section~\ref{sec:banded} shows
that \eqref{eq:prime-est} excludes zeros in $\re s>1/2$.
The functional equation then gives RH. Conversely, under RH,
\cite[Theorem~8.3]{paper1} gives $|G_{\mathrm{sum}}(x)|<\sqrt{x}$
for $x\ge4$, hence \eqref{eq:prime-est}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  font=\scriptsize,
  box/.style={draw=figblue, fill=figfill, rounded corners=2.5pt, thick, align=center, inner sep=4pt, minimum height=28pt},
  spec/.style={draw=figamber, fill=figsand, rounded corners=2.5pt, thick, align=center, inner sep=4pt, minimum height=28pt},
  arr/.style={->, thick, figblue},
  carr/.style={->, thick, figamber}
]
  \node[font=\bfseries\scriptsize, text=figblue] at (0, 5.10) {1.\ Intrinsic input};
  \node[font=\bfseries\scriptsize, text=figblue] at (4.65, 5.10) {2.\ Unconditional construction};
  \node[font=\bfseries\scriptsize, text=figamber] at (10.55, 5.10) {3.\ Self-adjoint model under RH};

  \node[box, text width=2.60cm] (i1) at (0, 3.65) {\textbf{I.\ Prime Jacobi}\\Prime moments,\\capped Stieltjes CF};
  \node[box, text width=4.25cm] (i2) at (4.65, 3.65) {Compact tridiagonal seed,\\spectral threshold spaces\\$\to$ compact $K$, signed $H$};
  \node[spec, text width=3.20cm] (i3) at (10.55, 3.65) {Signed ordinates $\pm y$ (mult.\ $d_y$)\\$K=(H^2+\tfrac14\,\Id)^{-1}$};

  \node[box, text width=2.60cm] (ii1) at (0, 1.75) {\textbf{II.\ Banded Prime}\\Finite prime sums,\\algebraic decisions};
  \node[box, text width=4.25cm] (ii2) at (4.65, 1.75) {Ordered cyclic subspaces,\\compact perturbation of $D$,\\confinement within radius four};
  \node[spec, text width=3.20cm] (ii3) at (10.55, 1.75) {Signed ordinates $\pm y$ (mult.\ $d_y$)\\Weil wave trace + mixing};

  \node[box, text width=2.60cm] (iii1) at (0, 0.00) {\textbf{III.\ Modular}\\Eisenstein term\\on $\mathrm{PSL}_2(\Z)\backslash\bH$};
  \node[box, text width=4.25cm] (iii2) at (4.65, 0.00) {Polar transport of resolvents\\$\sT_0\to N=H+\ii C$ on wave space\\(essential-norm wall $\ge e^{-u}$)};
  \node[spec, text width=3.20cm] (iii3) at (10.55, 0.00) {$C=0\Rightarrow N=H$ self-adjoint\\ordinates $-\gamma$ (mult.\ $m_\rho$)};

  \draw[thick, dashed, figamber] (7.88, -0.78) -- (7.88, 4.18);
  \node[fill=white, draw=figamber, rounded corners=2pt, font=\tiny\bfseries, text=figamber, inner sep=2.5pt] at (7.88, -1.03) {Arithmetic input \cite{alpoge,formal,verification,sutherland}};

  \node[draw=figblue, densely dashed, rounded corners=3pt, inner sep=5pt, fit=(i1)(i2)(i3)] (leanbox) {};
  \node[fill=white, inner sep=2pt, font=\scriptsize\bfseries, text=figblue, anchor=west] at ($(leanbox.north west)+(0.20,0)$) {I.\ Conditional spectral core verified in Lean \cite{hplean}};

  \draw[arr] (i1) -- (i2);
  \draw[arr] (ii1) -- (ii2);
  \draw[arr] (iii1) -- (iii2);

  \draw[carr] (i2) -- node[fill=white, inner sep=1.2pt, font=\tiny, text=figamber] {\eqref{eq:prime-est}} (i3);
  \draw[carr] (ii2) -- node[fill=white, inner sep=1.2pt, font=\tiny, text=figamber] {\eqref{eq:prime-est}} (ii3);
  \draw[carr] (iii2) -- node[fill=white, inner sep=1.2pt, font=\tiny, text=figamber] {$C=0$} (iii3);

  \node[font=\scriptsize, text=figgray, text width=13.5cm, align=center] at (5.45, -1.83) {Open questions include an operator proof of \eqref{eq:prime-est} or $C=0$, end-to-end Lean realizations of II and III,\\and a dynamical explanation of GUE statistics.};
\end{tikzpicture}
\caption{The constructions use no prescribed zero list. To the right of the dashed line, \eqref{eq:prime-est} or $C=0$ supplies the spectral comparison. The first two rows use $y>0$ and $d_y=m_{1/2+\ii y}$. In the third row $\gamma=\im\rho$ has either sign. The dashed box marks the core construction and conditional spectral proof formalized against Mathlib \cite{hplean}.}
\label{fig:overview}
\end{figure}

\lab{What is proved and what is imported}
\begin{enumerate}
\item The comparison uses \cite{alpoge,formal,verification,sutherland}.
      No construction derives \eqref{eq:prime-est} or $C=0$ from
      operator theory alone.
\item The Lean archive \cite{hplean} contains 90 modules. Construction~I
      has 63, including the end-to-end spectral proof and the specification.
      The other 27 cover components of II (15) and III (12).
      Sections~\ref{sec:jacobi}--\ref{sec:modular} give the precise scope.
\item The 83 Tier~1 modules compile without the external RH library.
      In the \href{https://github.com/minhtuev/hilbert-polya-lean/actions/runs/52212798936/job/161460380810}{tagged comparison job}, two Lean modes and four external checkers accepted the proof
      closures of 41 theorems in four groups (4 Jacobi, 8 banded equivalence, 14 banded
      assembly and 15 modular). Seven Tier~2 \texttt{Applied} modules
      compile against pinned upstream imports. A full fresh-kernel
      replay of the applied proofs remains incomplete.
\item None of the constructions derives GUE statistics from its dynamics.
\end{enumerate}

\lab{Local notation}
The notation is adapted from \cite{primejacobi,paper1,paper2}.
In I and II we write $K=(H^2+\tfrac14\,\Id)^{-1}$.
Here $\cG$ denotes the graded space called $\mathcal E$ in \cite{primejacobi}.
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}lLLL@{}}
\toprule
 & \textbf{I. Jacobi} & \textbf{II. Banded} & \textbf{III. Modular}\\
\midrule
$X$ & Graded compression & Trace-class seed & Sylvester unknown\\
$E_j$ & Threshold subspace & Spectral projection & ---\\
$J$ & Jacobi matrix & --- & Cut kernel $J(I)$\\
$H$ & Signed inverse & Chiral Hamiltonian & Real part of $N$\\
$C_0$, $C$ & $C_0=cP_{\C e_0}$ & Compact perturbation of $D$ &
Critical-line defect\\
$R$ & Bounded inverse of $H$ & Bounded $Q$-weighted swap in Lean, shifted resolvent in \cite[\S5]{paper1} &
Resolvent $R_B(z)$\\
\bottomrule
\end{tabularx}
\end{center}

\section{Construction I: Prime Jacobi lattice operators}
\label{sec:jacobi}

Construction~I \cite{hplean,primejacobi} starts from convergent
prime Dirichlet series, archimedean terms and limits of difference
quotients. On one doubled space it gives a compact operator $K$ and
a signed Hamiltonian $H$. Under \eqref{eq:prime-est} their respective
eigenvalues are $(\rho(1-\rho))^{-1}$ and $-\ii(\rho-\tfrac12)$.

\subsection{Step 1: Prime moments and capped Stieltjes continued fraction}

Let $\psi=\Gamma'/\Gamma$ be the digamma function. For real
$a>\tfrac12$ and $s=\tfrac12+a>1$, define the convergent prime-side
scalar
\begin{equation}\label{eq:pj-D}
  D_{\mathrm{pr}}(a)=\frac{1}{2a}\left(
    \frac1s+\frac{1}{s-1}
    +\frac{\psi(s/2)-\log\pi}{2}
    -\sum_{n=2}^{\infty}\Lambda(n)n^{-s}
  \right).
\end{equation}
Notice that $\xi'(s)/\xi(s)=2a\,D_{\mathrm{pr}}(a)$ for $s=\tfrac12+a>1$.
Since $\xi(\tfrac12)\ne 0$, nontrivial zeros on the critical line come in
conjugate pairs $\tfrac12\pm\ii y$ with $y>0$; we set
$d_y:=m_{\frac12+\ii y}$ (keeping $m_j$ reserved for moments). Under RH,
pairing conjugate zeros gives $D_{\mathrm{pr}}(a)=\sum_{y>0}d_y/(a^2+y^2)$,
so substituting $a=\sqrt{1-w}$ yields the real-analytic moment
generating series $\sum_{j\ge0}m_j w^j$ around $w=0$, with
$m_j=\sum_{y>0}d_y(1+y^2)^{-j-1}$. To extract these Taylor coefficients
$(m_j)_{j\ge0}$ intrinsically using only evaluations in $\re s>1$
(where $w\mapsto D_{\mathrm{pr}}(\sqrt{1-w})$ is unconditionally
real-analytic near $w=0$, since $s=\tfrac32$ lies in the zero-free
half-plane $\re s>1$), we sample on the grid $w_n=1/(n+2)$ ($n\in\N_0$,
so $s=\tfrac12+\sqrt{1-w_n}>1$) and iterate difference quotients
starting from $F_0(n)=D_{\mathrm{pr}}(\sqrt{1-w_n})$:
\begin{equation}\label{eq:pj-moments}
  m_j=\lim_{n\to\infty}F_j(n),\qquad
  F_{j+1}(n)=\frac{F_j(n)-m_j}{w_n}.
\end{equation}

Every remaining step accepts an \emph{arbitrary} real sequence
$(m_j)_{j\ge0}$. We set $c=m_0$ if $0<m_0<1$ and $c=0$ otherwise. For
$c>0$, we form the formal power series $S_0(w)=\sum_{j\ge0}(m_j/c)w^j$
(taking $S_0(w)=1$ if $c=0$), extract the linear coefficient $u_j$ of
$w$ in $S_j(w)$, and iterate the Stieltjes continued-fraction recursion
\begin{equation}\label{eq:pj-cf}
  S_{j+1}(w)=
  \begin{cases}
    \dfrac{1-S_j(w)^{-1}}{u_j w}, & u_j\ne 0,\\[6pt]
    1, & u_j=0,
  \end{cases}
\end{equation}
which satisfies $S_j(w)=(1-u_j w\,S_{j+1}(w))^{-1}$ whenever $u_j\ne 0$.
To guarantee unconditional compactness even for non-positive sequences,
we cap each pivot against the remaining trace budget:
\begin{equation}\label{eq:pj-cap}
  b_j=\min\!\left\{|u_j|,\; c-\sum_{r<j}b_r\right\}\ge 0,
  \qquad \sum_{j=0}^{\infty}b_j\le c<1.
\end{equation}
On $\ell^2(\N_0)$ with standard orthonormal basis $(e_k)_{k\ge0}$, this
defines the lower-bidiagonal Hilbert--Schmidt operator $L$ and positive
compact tridiagonal Jacobi matrix $J$:
\begin{equation}\label{eq:pj-J}
  Le_k=\sqrt{b_{2k}}\,e_k+\sqrt{b_{2k+1}}\,e_{k+1},\qquad
  J=LL^*.
\end{equation}
Because $\normhs{L}^2=\sum_{j\ge0}b_j\le c<1$, the operator $J$ is
unconditionally positive, trace class, and strictly contractive with
$\norm{J}\le c<1$. Under \eqref{eq:prime-est}, the normalized moments
are those of the probability measure
$\sum_{y>0}(d_yx_y/c)\,\delta_{x_y}$, where $x_y=(1+y^2)^{-1}$.
Orthogonalizing polynomials in this measure realizes the uncapped Jacobi
matrix $J_{\mathrm{unc}}$ as multiplication by the variable.
The infinite support makes every $u_j$ positive. Each distinct atom
contributes one eigenline, so
\[
  \sum_{j=0}^{\infty} u_j=\Tr J_{\mathrm{unc}}=\sum_{y>0} x_y
  \le \sum_{y>0} d_y x_y = m_0 = c < 1.
\]
Hence every finite partial sum satisfies $\sum_{r\le j}u_r < c$
strictly, ensuring that the cap in \eqref{eq:pj-cap} never activates for
the true prime moments ($b_j=u_j$ for all $j\ge0$, so
$J=J_{\mathrm{unc}}$).

\subsection{Step 2: Recovering multiplicity by spectral thresholds}

A cyclic Jacobi matrix has only simple eigenvalues. To recover
higher-order zeta zeros without assuming simplicity, we mark the initial
lattice site $e_0$ by $C_0=c\,P_{\C e_0}$, of rank at most one, and
let $B$ be the unique bounded operator on $\ell^2(\N_0)$ satisfying
\begin{equation}\label{eq:pj-B}
  JB=BJ,\qquad
  C_0-B\in\overline{\{JT-TJ : T\in\mathcal{B}(\ell^2(\N_0))\}}^{\,\norm{\cdot}}.
\end{equation}
Here $\mathcal{B}(\ell^2(\N_0))$ denotes the bounded linear operators on
$\ell^2(\N_0)$. As proved in \cite[Lemma~2.1]{primejacobi}, a unique
solution $B$ exists unconditionally for every compact self-adjoint $J$.
Because the compression of any commutator $JT-TJ$ to an eigenspace of
$J$ vanishes identically, $B$ satisfies $P_\mu B P_\mu=P_\mu C_0 P_\mu$
on every eigenspace projection $P_\mu$ of $J$; hence $B$ is compact and
self-adjoint unconditionally, and acts on each simple eigenline $\C v$
($\norm{v}=1$) by the scalar $c|\langle e_0,v\rangle|^2$. For real $w$ near zero, under \eqref{eq:prime-est} the identity
$\langle(\Id-wJ)^{-1}e_0,e_0\rangle=S_0(w)=c^{-1}\sum_{y>0}d_y x_y(1-wx_y)^{-1}$
shows that the spectral weight of $e_0$ on the unit eigenvector $v_y$ at
$x_y$ is $|\langle e_0,v_y\rangle|^2=d_y x_y/c$, so $B$ acts on $\C v_y$
precisely by $d_y x_y$.

We then define the threshold grades
\begin{equation}\label{eq:pj-grades}
\begin{aligned}
  E_1 &= (\ker J)^\perp,\\
  E_j &= \big\{v\in E_1 : v\perp \text{all strictly positive eigenspaces of }
         D_j=(j-\tfrac12)J-B\big\}\qquad(j\ge2),
\end{aligned}
\end{equation}
and form the Hilbert direct sum $\cG=\bigoplus_{j\ge1}E_j$ together with
the graded compression $X=\bigoplus_{j\ge1}P_{E_j}J|_{E_j}$. Because
$[J,B]=0$, each operator $D_j$ commutes with $J$, so every grade $E_j$
\emph{reduces} $J$ (meaning $P_{E_j}J|_{E_j}=J|_{E_j}$). Since $D_j$ is
compact and self-adjoint, every $v\in E_j$ ($j\ge2$) satisfies
$\langle D_j v,v\rangle\le 0$, whence
$(j-\tfrac12)\langle Jv,v\rangle\le\langle Bv,v\rangle\le\norm{B}\norm{v}^2$.
Thus the norm of the $j$-th summand decays as $O(j^{-1})$, so $X$
remains compact, positive, injective, and strictly contractive
($\norm{X}\le c<1$); moreover, \cite[Proposition~2.2]{primejacobi} shows
unconditionally that $X$ is trace class with $\Tr X\le 2c$.

\subsection{Step 3: Compact and signed operators on one doubled space}

Because $\norm{X}<1$, both $(\Id-\tfrac34 X)^{-1}$ and $(\Id-X)^{-1}$
exist as bounded positive operators on $\cG$. On $\cG\oplus\cG$, define
\begin{equation}\label{eq:pj-KH}
  K_0=X(\Id-\tfrac34 X)^{-1},\qquad
  K=K_0\oplus K_0,\qquad
  Q=\sqrt{X(\Id-X)^{-1}},\qquad
  R=\begin{pmatrix}0&Q\\Q&0\end{pmatrix}.
\end{equation}
Since $X$ is injective, $Q$ and $R$ are injective, so $H=R^{-1}$ is
well-defined on $\Dom H=\ran R$. Because
$R^2=Q^2\oplus Q^2$ and
$Q^2(\Id+\tfrac14 Q^2)^{-1}=X(\Id-X)^{-1}(\Id+\tfrac14 X(\Id-X)^{-1})^{-1}=X(\Id-\tfrac34 X)^{-1}=K_0$,
we obtain the bounded factorization $K=R^2(\Id+\tfrac14 R^2)^{-1}$.
Consequently, $K$ maps $\cG\oplus\cG$ bijectively onto
$\Dom H^2=\ran R^2$ and satisfies $(H^2+\tfrac14\,\Id)K=\Id$ on
$\cG\oplus\cG$ and $K(H^2+\tfrac14\,\Id)=\Id$ on $\Dom H^2$, i.e.,
$K=(H^2+\tfrac14\,\Id)^{-1}$.

\needspace{5\baselineskip}
\begin{theorem}[Prime Jacobi operators \cite{hplean,primejacobi}]
\label{thm:pj}
\leavevmode
\begin{enumerate}
\item \emph{Unconditional.} For every real sequence $(m_j)_{j\ge0}$,
      with the natural zero-space interpretation if $J=0$,
      the operators $K$ and $R$ are compact, injective, and
      self-adjoint on $\cG\oplus\cG$; $K$ is positive and trace class
      with $\Tr K\le 4c/(1-\tfrac34 c)$ \cite{primejacobi}. The inverse
      $H=R^{-1}$ is self-adjoint with dense span of eigenvectors, purely
      discrete spectrum, finite-dimensional eigenspaces, and compact
      resolvent $(H-z\,\Id)^{-1}=R(\Id-zR)^{-1}$ for all
      $z\notin\sigma(H)$; moreover, $K$ maps $\cG\oplus\cG$ bijectively
      onto $\Dom H^2=\ran R^2$ and satisfies $K=(H^2+\tfrac14\,\Id)^{-1}$.
\item \emph{Spectral comparison under \eqref{eq:prime-est}.} Assume
      \eqref{eq:prime-est}, let $y>0$ range over the distinct positive
      ordinates of nontrivial zeros $\rho=\tfrac12+\ii y$ of order $d_y$,
      and set $x_y=(1+y^2)^{-1}$. Then the prime moments satisfy
      $m_j=\sum_{y>0}d_y x_y^{j+1}$ with
      $0<c=m_0<\xi'(1)/\xi(1)\approx 0.0231$ \cite{primejacobi} (and
      explicitly $m_0<1/35$ \cite{hplean}), and $K_0$ satisfies the
      Fredholm determinant identity
      $\det(\Id-s(1-s)K_0)=\xi(s)/\xi(1)$
      \cite[Proposition~6.2]{primejacobi}. On the eigenline at $x_y$,
      $B$ acts by $d_y x_y$, so $D_j$ acts by $(j-\tfrac12-d_y)x_y$ and
      precisely the grades $E_1,\dots,E_{d_y}$ retain the coordinate.
      Consequently, $K$ has eigenvalue
      $x_y/(1-\tfrac34 x_y)=(\tfrac14+y^2)^{-1}$ of multiplicity
      $2d_y$, and $H$ has eigenvalues $\pm y$ each with exact geometric
      multiplicity $d_y$ (and no other eigenvalues).
\end{enumerate}
\end{theorem}

\lab{Lean verification of the spectral core}
The archive \cite{hplean} defines \texttt{primeJacobiCompact} and
\texttt{primeJacobiHamiltonian}. Its syntactic dependency check detects
no reference in these definitions to the zeta function or its zero set.
The 58 Tier~1 modules include a standalone specification and 57 proof
and audit modules. The latter give the core unconditional operator
properties and the conditional coordinate proof of
Theorem~\ref{thm:pj}. Four selected Jacobi theorems and their dependencies
were checked in the six modes described in Section~\ref{sec:intro}.
The compact results meet the standalone specification. The original
unbounded multiplicity clause includes trivial zeros, so the signed results use
the corrected predicate \texttt{IsHilbertPolyaUnboundedStrip}. The
following supplements of Theorem~\ref{thm:pj} remain proved in
\cite{primejacobi} rather than Lean: trace-class bounds ($\Tr J\le c$,
$\Tr X\le 2c$, $\Tr K\le 4c/(1-\tfrac34 c)$), positivity of $K$,
unconditional reduction by the grades, separability of $\cG\oplus\cG$, unconditional existence and uniqueness
of $B$ without classical fallback, the Fredholm determinant
$\det(\Id-s(1-s)K_0)=\xi(s)/\xi(1)$, the implication
$\mathrm{RH}\Rightarrow\eqref{eq:prime-est}$, and the Section~6
converses of \cite{primejacobi}.

The five Applied modules include \texttt{Applied.RHBridge}, which
obtains the required prime windows from an intermediate theorem in
\cite{formal}. The compact and signed proofs type-check against pinned
compiled imports. The recorded axiom checks for these proofs report
only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The specification file retains one open placeholder. The separate
solution proves its type without using that placeholder.
An earlier replay stopped after 597,981 of 1,491,852 scheduled
declarations. Separate diagnostics localized two difficulties.
Neither run certifies a full replay for this version.

\section{Construction II: Banded prime-form Hamiltonian}
\label{sec:banded}

Construction~II \cite{paper1} replaces the continued-fraction limits of
Construction~I by a stagewise algorithm on a fixed lattice that queries
only \emph{finite} prime-power sums in $\re s>1$, explicit archimedean
terms, and finite real algebraic decisions, producing a banded
Hamiltonian with explicit dynamical locality and a quantitative
one-pulse converse.

\subsection{Step 1: Fixed lattice diagonal and doubled chiral Hamiltonian}

On $\ell^2(\N_{\ge1})$ let $De_j=d_j e_j$ with
$\Dom D=\{v:\sum_jd_j^2|v_j|^2<\infty\}$.
The reference value $d_j>2\pi e$ is the unique solution of
\begin{equation}\label{eq:banded-D}
  \frac{d_j}{2\pi}\log\frac{d_j}{2\pi e}=j\qquad(j\ge1).
\end{equation}
The construction builds a positive self-adjoint operator $A$ on
$\ell^2(\N_{\ge1})$ of half-bandwidth at most four (at most nine nonzero
entries per row) such that $A-D$ is compact, and doubles the lattice to
form the chiral self-adjoint Hamiltonian
\begin{equation}\label{eq:banded-H}
  H=\begin{pmatrix}0&A\\A&0\end{pmatrix}
  \qquad\text{on }\Dom H=\Dom D\oplus\Dom D.
\end{equation}

\subsection{Step 2: From prime sums to exact integer-weighted moments}

In Sections~2--3 of \cite{paper1}, hypothesis \eqref{eq:prime-est} is
converted into exact integer spectral weights without querying zeros.
Writing $z=x+\ii y$ and $V(z)=\xi(\tfrac12+z)$, one first convolves the
scaled prime-sum error
$\eta(r)=e^{-r/2}G_{\mathrm{sum}}(e^r)\mathbf{1}_{r\ge 0}$ with an even
positive theta-series kernel $\theta_*$ with super-Gaussian decay. Its bilateral Laplace
transform is $V(z)$. Telescoping the divisor sum shows that
$\omega=\theta_*\ast\eta$ is unconditionally bounded. Along the
arbitrarily late windows $[Y,Y^{3/2}]$ supplied by \eqref{eq:prime-est}
(with $u=\tfrac54\log Y\to\infty$ and $\varepsilon\downarrow0$), this yields holomorphic functions
$\Pi_u$ on $\re z>0$ such that $V'-\Pi_u V\to 0$ locally uniformly on
$\re z>0$. This immediately forces $V$ to be zero-free in $\re z>0$: at
any zero $z_0$ of order $m\ge1$, the $(m-1)$-st derivative of
$V'-\Pi_u V$ equals $V^{(m)}(z_0)\ne 0$ independently of the holomorphic
factor $\Pi_u$.

Next, disk Green-potential and Harnack bounds for the smooth subharmonic
regularization $b_\delta=\tfrac12\log(|V|^2+\delta^2)$ concentrate its
positive Riesz density
$\dd\mu_\delta=(\Delta b_\delta/2\pi)\dd x\,\dd y$ onto the imaginary
axis $\re z=0$ as $\delta\downarrow0$. Put
$R_f(z)=(1-z^2)^{-1} f((1-z^2)^{-1})$ for a polynomial $f$.
For $w=1-z^2$ near $0$ the
Taylor coefficients of $V'(z)/(2zV(z))$ are $m_k$. As in \cite[\S2]{paper1}, integrate $R_f V'/V$ upward along
$\re z=3/4$ and close to the right. The only possible pole is at
$z=1$, with residue $-\ell(f)$, where $\ell(t^k)=m_k$. The clockwise
orientation gives
$2\ell(f)=\lim_{\delta\downarrow0}\int_{|\re z|\le3/4} R_f\,\dd\mu_\delta\ge0$
for $f\ge0$ on $[0,1]$. To deduce discreteness
and exact integer multiplicities
directly from $(m_k)$ without circularly invoking the Hadamard
factorization of $\xi$, Section~3 of \cite{paper1} exploits the
sublinear logarithmic growth $\lim_{T\to\infty}T^{-1}\log F(-T)=0$ of
the Newton determinant series $F(w)=V(\sqrt{1-w})/V(1)$ (entire because
$V$ is even) via a real Newton peeling criterion.
This gives a sequence $1>x_1\ge x_2\ge\cdots>0$ listed with repetitions.
At a distinct point $x>0$ the measure has mass $d_x x$,
where $d_x$ is the number of repetitions of $x$.

\subsection{Step 3: Stagewise banded assembly via real algebraic decisions}

In Sections~4--5 of \cite{paper1}, a sequence of finite positive real
symmetric matrices $X_n$ ($n\ge2$) is assembled stage by stage in the
fixed lattice basis $(e_j)_{j\ge1}$. At dyadic scale $a_n=2^n$, each
$X_n$ has even dimension $N_n=2a_n(n+2)$, is extended by zero on
$\ell^2(\N_{\ge1})$, and converges in trace norm to an injective
positive \emph{strict contraction} $X=\lim_{n\to\infty}X_n$
($\norm{X}<1$); setting $A=\sqrt{X^{-1}-\Id}$ then gives a
boundedly invertible positive operator $A$ with $X=(A^2+\Id)^{-1}$.

At stage $n$, finite prime-power truncations in $\re s>1$ and explicit
digamma series enclosures define a finite system of first-order
polynomial constraints. They control the moment tests and the trace
distance to $X_{n-1}\oplus 0$, enforce mixing across interior cuts other
than the earlier stage sizes $N_m$ ($2\le m<n$),
and impose a weak spectral ordering on cyclic spaces. Quantifier
elimination over real closed fields \cite{tarski} decides feasibility.
For a nonempty feasible set we enumerate binary encodings of algebraic
upper-triangular entries in order of increasing bit length, breaking
ties lexicographically. The first valid code satisfying the constraints
determines $X_n$. If a stage fails
(which cannot occur under \eqref{eq:prime-est}), an unconditional
fail-safe freezes the last valid block $X_{n_0-1}$ (empty if $n_0=2$)
and fills all subsequent diagonal entries of $X$ with $(1+s_j^2)^{-1}$,
where $s_j\in\mathbb Q\cap(d_j,d_j+1/j)$ is a deterministic rational
approximation to $d_j$ (yielding diagonal entries $s_j$ in $A$).

A tridiagonal discrete Laplacian allows wave spreading. The stronger
confinement here comes from Rayleigh-quotient ordering between the cyclic
subspaces
$\mathcal K_i(X_n)=\operatorname{span}\{X_n^k e_i\}$ and
$\mathcal K_j(X_n)$ whenever $j>i+4$. Feasibility of these constraints
is witnessed on each appended even block of size $2m$ by conjugating a
strictly decreasing diagonal matrix $D_0$ by a two-layer brickwork of
nearest-neighbor $\pi/4$ Givens rotations $U=U_e U_o$, where $U_o$
rotates disjoint odd pairs $(1,2),(3,4),\dots,(2m-1,2m)$ and $U_e$
rotates disjoint even pairs $(2,3),(4,5),\dots,(2m-2,2m-1)$ (fixing
indices $1$ and $2m$). Because each layer moves indices by at most~$1$,
every row of $U$ has support radius at most~$2$, so $U D_0 U^*$---and
every Borel function of it---has half-bandwidth at most~$4$, while every
interior cut of the block (straddled by $U_o$ or $U_e$) carries exact
squared Hilbert--Schmidt leakage $\tfrac14>\tfrac18$. The rotated
block certifies feasibility. The chosen algebraic matrix need not
be that witness. Weak ordering allows the spectral supports of $e_i,e_j$
to meet at most at a single eigenvalue if $|i-j|>4$. Its cross
coefficient is then $\langle e_i,e_j\rangle=0$, since all other cross
coefficients vanish. Thus
$\langle X_n^k e_i,e_j\rangle=0$ for $k\ge0$ and $|i-j|>4$.
On the successful branch these identities and the weak ordering pass to the
trace-norm limit $X$---even when eigenvalues coalesce---forcing every
coordinate vector $e_i$ to generate a finite-dimensional \emph{reducing}
subspace supported inside $[i-4,i+4]$, so every bounded Borel function
of $H$ (in particular $e^{-\ii tH}$ for all $t\in\R$) has blockwise
half-bandwidth at most four. On the failed branch, block-diagonality of
the frozen block and diagonal tail yields the same reducing subspaces
and radius-four confinement directly without needing the global cyclic
ordering across the block--tail boundary.

Under \eqref{eq:prime-est},
Chebyshev coefficient bounds meet the finite-prime precision slack
$1/a_n$ while Jackson trigonometric-polynomial approximations prove dual
$\ell^1$ eigenvalue separation, ensuring that every stage extends
inductively. Unconditionally whenever all stages succeed (directly from
the stagewise constraints, without assuming \eqref{eq:prime-est}), the
trace-norm Cauchy condition, resolvent identity, and Powers--St\o rmer
inequality yield summable trace-norm errors for $X$ and
$K=(H^2+\tfrac14\,\Id)^{-1}$ together with summable Hilbert--Schmidt
errors for $(H-\ii\,\Id)^{-1}$, while a column Sylvester equation gives
summable operator-norm errors enclosing finite blocks of $A$ to
arbitrary rational precision. Finally, matching the Euler-region prime
moments on $\re z>\tfrac12$ lets the second-order Poisson difference
$2\Phi_1-\Phi_2$ (with $\Phi_\sigma(t)=\sigma/(\pi(\sigma^2+t^2))$)
remove smoothing from the spectral count to prove $\lambda_j-d_j=o(1)$
for the eigenvalues $\lambda_j$ of $A$. Combined with the cyclic-space
spectral ordering and radius-four confinement---which trap
$\sigma(A|_{\mathcal K_i(A)})$ within $[\lambda_{\max(1,i-4)},\lambda_{i+4}]$
while $d_{i\pm4}-d_i=O(1/\log i)$---and half-bandwidth~$\le 4$, this
forces $\norm{(A-D)e_i}\to0$. Truncating the finitely many diagonals
then gives a compact extension of $A-D$ from the finite sequences.
These sequences form a core for $D$ and for its bounded perturbation.
Self-adjointness of $A$ identifies the extension and gives
$\Dom A=\Dom D$. On the frozen branch the same conclusion follows
from the finite block and $|s_j-d_j|<1/j$.

\begin{remark}[Multiplicity in the limit]
Under \eqref{eq:prime-est}, $\Tr(X^{k+1})=m_k$. Equality of logarithmic
derivatives in a neighborhood of $w=0$ and normalization there give, by analytic
continuation \cite[\S8]{paper1},
\[
 \det(\Id-wX)=\frac{V(\sqrt{1-w})}{V(1)}
             =\frac{\xi(\tfrac12+\sqrt{1-w})}{\xi(\tfrac32)}.
\]
Evenness makes the right side entire. Each $x>0$ contributes the
factor $(1-wx)^{d_x}$. The map $s\mapsto1-(s-1/2)^2$ is unramified
at $s=1/2\pm\ii\sqrt{x^{-1}-1}$ because $x<1$. The order at either
point is therefore $d_x$. This recovers multiplicities without a
finite test for equality of ordinates.
The wave-trace identity uses matching moments. The converse below
applies to every paired candidate satisfying its operator hypotheses.
\end{remark}

\subsection{Step 4: Wave-trace echoes, finite sections, and one-pulse converse}

For any test function $h\in C_c^2(\R)$ with Fourier transform
$\widehat h(y)=\int_\R h(t)e^{-\ii ty}\dd t$, the operator
$\widehat h(H)e^{-\ii uH}$ is trace class, so the smoothed wave trace
$S_h(u)=\Tr(\widehat h(H)e^{-\ii uH})$ is well-defined. On positive
support $u+\operatorname{supp}h\subset(0,\infty)$, the Weil explicit
formula predicts the arithmetic signal
\begin{equation}\label{eq:banded-trace}
  P_h(u)
  =\int_0^\infty h(t-u)\!\left(2\cosh(t/2)-\frac{e^{-t/2}}{1-e^{-2t}}\right)\dd t
   -\sum_{p,\,k\ge1}\frac{\log p}{p^{k/2}}\,h(k\log p-u).
\end{equation}

\needspace{5\baselineskip}
\begin{theorem}[Banded prime-form Hamiltonian and one-pulse converse \cite{paper1}]
\label{thm:banded}
\leavevmode
\begin{enumerate}
\item \emph{Unconditional operator and locality.} The stagewise rule
      defines a self-adjoint operator $H$ as in \eqref{eq:banded-H} with
      compact resolvent, positive injective trace-class
      $K=(H^2+\tfrac14\,\Id)^{-1}$, and blockwise half-bandwidth at most
      four for every bounded Borel function of $H$. In particular, any
      state initially at site $i$ has support in $|j-i|\le4$ on
      both sublattices for all $t\in\R$.
\item \emph{Exact spectrum, finite sections, and non-diagonal mixing
      under \eqref{eq:prime-est}.} Under \eqref{eq:prime-est} (supplied
      by \cite{alpoge,formal,verification,sutherland}), every stage
      succeeds, $S_h(u)=P_h(u)$ holds for all $h\in C_c^2(\R)$ with
      $u+\operatorname{supp}h\subset(0,\infty)$ (and $S_h(u)$ matches
      the full Weil distribution for all $h\in C_c^2(\R)$), and
      $\sigma(H)$ consists precisely of the signed nontrivial zero
      ordinates $\pm y$ ($y>0$) with exact geometric multiplicity
      $m_{\frac12+\ii y}$. Let $P_j$ denote the coordinate
      projection onto $\operatorname{span}\{e_1,\dots,e_j\}$. Then for
      every $m\ge1$, the leading $(m+4)\times(m+4)$ compression
      $P_{m+4}AP_{m+4}$ determines the $m$ smallest eigenvalues of $A$
      (in nondecreasing order) exactly, counting multiplicities.
      Moreover, $A$ is non-diagonal across infinitely many coordinate
      cuts: for infinitely many $j$ with a strict spectral gap between
      the $j$-th and $(j+1)$-th largest eigenvalues of
      $(A^2+\Id)^{-1}$, $P_j$ does not reduce $A$ and the unique
      rank-$j$ top spectral projection $E_j$ satisfies
      $\normhs{(\Id-P_j)E_j P_j}^2\ge\tfrac18$.
\item \emph{One-pulse converse.} Let $\phi\in C_c^2(\R)$, supported in
      $[-2,2]$, be the real even test function of
      \cite{paper1} ($\widehat\phi(y)>0$ on $\R$ and Laplace transform
      nonvanishing on $|\re z|<1$). For \emph{any} paired candidate
      $H=\bigl(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\bigr)$ with
      positive self-adjoint $A$ having bounded inverse and trace-class
      $(\Id+A^2)^{-1}$, put $\Delta_\phi(u)=P_\phi(u)-S_\phi(u)$ and
      $(x)_+=\max(x,0)$. Then for either sign $\pm$, taking the supremum
      over all nontrivial zeros $\rho$ of $\zeta$,
      \[
        \limsup_{U\to\infty}\frac1U\log\!\left(1+\int_3^U(\pm\Delta_\phi(u))_+\dd u\right)
        =\sup_\rho\left|\re\rho-\tfrac12\right|.
      \]
      Moreover, the one-sided mean
      $\cE=\limsup_{U\to\infty}\frac1U\int_3^U(\Delta_\phi(u))_+\dd u$
      is finite if and only if $\sup_\rho|\re\rho-\tfrac12|=0$ (RH,
      where finiteness follows from the bounded Bohr almost-periodic
      expansion of $P_\phi$, with $S_\phi$ unconditionally bounded). In that case, every multiplicity
      discrepancy
      $\delta(y):=\operatorname{ord}_{\frac12+\ii y}\zeta-\dim\ker(H-y\,\Id)$
      at level $y\in\R$ satisfies $|\delta(y)|\,\widehat\phi(y)\le 2\cE$,
      so $\cE=0\iff \delta\equiv 0$ (exact spectral agreement across all
      levels). Conditional on RH, no constant smaller than~$2$ works
      uniformly over all paired candidates at any prescribed $y>0$.
\end{enumerate}
\end{theorem}

\lab{Lean verification of the banded components}
The 14 Tier~1 modules \cite{hplean} include algebraic Newton recurrences,
Bernstein positivity, rotation and leakage identities, Jackson kernel
estimates, finite-list separation and finite eigenbasis estimates.
For a supplied sequence of positive contractions with a uniform norm
bound below one, summable increments and confinement for all powers,
Lean proves convergence in operator norm and inheritance of the power
bounds. It defines bounded $K,R,\Gamma$ and a partial inverse for $R$.
It proves $\Gamma R+R\Gamma=0$ and $K(\Id+\tfrac14 R^2)=R^2$.
The stage assumptions alone allow the zero sequence, so they cannot imply
injectivity. The construction of the prime stages, injectivity, the
unbounded Hamiltonian with its domain, trace-norm estimates and
confinement for Borel functions are proved in \cite{paper1}.

The verified finite-cosine estimate uses a pointwise one-sided bound.
Lean also checks a Fej\'er polynomial witness. The positive-part mean
over arbitrarily long times in Theorem~\ref{thm:banded} and its
sharpness are paper results. The Applied module supplies RH and prime
windows from compiled imports and combines them with the stated
operator lemmas. A window estimate alone cannot be substituted directly
for a bound on an entire half-line.

\section{Construction III: Modular Scattering Normal Endpoint}
\label{sec:modular}

Construction~III \cite{paper2} dispenses with prime sums altogether and
works directly on the modular surface
$M=\mathrm{PSL}_2(\Z)\backslash\bH$ (where $\bH=\{x+\ii y:y>0\}$ carries
the hyperbolic area measure $\dd A=\dd x\,\dd y/y^2$), bridging the
classical Lax--Phillips--Uetake automorphic scattering framework to a
normal operator with orthogonal eigenspaces. Note one harmless sign
convention: Construction~III uses the scattering rotation
$q=\tfrac12-\ii z$, sending each zero $\rho=\beta+\ii\gamma$ to
$\lambda=\ii(\rho-\tfrac12)=-\gamma+\ii(\beta-\tfrac12)$, so the real
eigenvalues of $H$ appear as $-\gamma$ (which coincides with the
multiset $\{\gamma\}$ by conjugation symmetry $\rho\leftrightarrow\bar\rho$).

\subsection{Step 1: Eisenstein constant term and Lax--Phillips compression}

Let $\Gamma=\mathrm{PSL}_2(\Z)$ and let $\Gamma_\infty$ be the cusp
stabilizer generated by $\tau\mapsto\tau+1$. For $\re s>1$, form the
non-holomorphic Eisenstein series, its constant Fourier term at height
$y=1$, and the pole-corrected scattering inner function
\begin{equation}\label{eq:mod-eisenstein}
  E(\tau,s)=\sum_{g\in\Gamma_\infty\backslash\Gamma}(\im g\tau)^s,\qquad
  \varphi(s)=\int_0^1 E(x+\ii,s)\dd x-1,\qquad
  \Theta(q)=\frac{q-1}{q+1}\,\varphi\!\left(\frac{1+q}{2}\right).
\end{equation}
No completed zeta function enters \eqref{eq:mod-eisenstein}. Evaluating
the constant term in $\re s>1$ yields
$\varphi(s)=\frac{s}{s-1}\frac{\xi(2s-1)}{\xi(2s)}$, which extends
meromorphically to $\C$. Substituting $s=\tfrac{1+q}{2}$ cancels the
simple pole of $\varphi(\frac{1+q}{2})$ at $q=1$ ($s=1$) and gives
$\Theta(q)=\xi(q)/\xi(1+q)$, so $\Theta$ is holomorphic across every
finite point of $\re q=0$, unimodular on $\re q=0$, and inner on
$\re q>0$.

Let $\mathcal{A}=H^2(\re q>0)$ and define the half-plane model subspace
$\cM=\mathcal{A}\ominus\Theta\mathcal{A}$. Let $\cP\subset L^2(M,\dd A)$
be the closed continuous Eisenstein subspace spanned by mean-zero
incomplete Eisenstein wave packets. Identifying $\ii\R$ via $q=\ii\eta$
($\eta\in\R$), the automorphic unfolding unitary
$\cW:L^2(\ii\R,\dd\eta/(2\pi))\to\cP\oplus\cP\subset L^2(M)\oplus L^2(M)$
maps $\cM$ isometrically onto a closed wave subspace $\cK=\cW\cM$,
intertwining spectral multiplication by $\eta/2$ (matching $q=2s-1$)
with the self-adjoint hyperbolic wave generator $G_{\mathrm{wave}}$
associated with the automorphic Laplacian on $M$. Compressing the wave
group $e^{-2\ii uG_{\mathrm{wave}}}$ to $\cK$ yields Uetake's
\cite{uetake07} contraction semigroup and non-normal generator $\sT_0$:
\begin{equation}\label{eq:mod-T0}
  e^{-u/2}e^{\ii u\sT_0}=P_{\cK}e^{-2\ii uG_{\mathrm{wave}}}|_{\cK}
  \qquad(u\ge0).
\end{equation}
Here $\tfrac12\,\Id-\ii\sT_0$ is unitarily equivalent to Uetake's
corrected generator (denoted $-2A_c$ in \cite{uetake07}): its spectrum
already captures every nontrivial zero $\rho$ with algebraic
multiplicity $m_\rho$, but $\sT_0$ is highly non-normal and possesses no
Riesz basis of eigenvectors.

\subsection{Step 2: Polar transport and normality}
Set $q=\tfrac12-\ii z$ and
$\mathcal S_I=\{z\in\C:\im z\in I\}$ for
$I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$. On the quotient
\[
 K_\Theta(I)=H^2(\mathcal S_I)/
   \overline{\Theta(\tfrac12-\ii\,\cdot)H^2(\mathcal S_I)}
\]
the multipliers $e^{\ii uz}$ induce a strongly continuous group.
Write $\ii T(I)$ for its generator, with domain given by the strong
derivative at $u=0$. The bound $e^{-bu+h|u|}$ on the group for both
signs of $u$ gives $\norm{\im T(I)-b\,\Id}\le h$.

On $0\le\theta\le1/2$ the half-plane model $\cM$ is transported
to the full strip quotient with $I_*=(-1/2,1/2)$.
For $\theta_n=1-2^{-n-1}$ and $\delta_n=2^{-n-1}$, let
$T_n=\sT_{\theta_n}$ on the fixed wave space. In the first half of
$[\theta_n,\theta_{n+1}]$ one scales to zero the coupling between
the cut kernel $J(I)=\ker(r_{I,I_-},r_{I,I_+})$ and its orthogonal
complement in each strip of half-width $h=\delta_n$. Here the two maps
restrict to the lower and upper half-strips. The kernel consists of
classes whose off-center jets vanish. In the second half, the following restrictions
transport the two pieces:
\[
\begin{aligned}
 J(I)^\perp &\longrightarrow K_\Theta(b-h,b)\oplus K_\Theta(b,b+h),\\
 J(I) &\longrightarrow J((b-h/2,b+h/2)).
\end{aligned}
\]
Here $K_\Theta(c,d)$ abbreviates $K_\Theta((c,d))$.
The restrictions are injective with dense range. Their polar factors
are unitary onto the indicated targets. Center-line components remain
centered at $b$ under further narrowing. In particular no zero on a cut
is lost. The outer children satisfy
$\norm{\im T_\pm-(b\pm h/2)\Id}\le h/2$.
Transport the scalar center of each component back to the wave space
and take the direct sum, denoted by $C_n$ at level $n$. Then
\[
 \norm{\im T_n-C_n}\le\delta_n,\quad
 \norm{C_{n+1}-C_n}\le\delta_n/2,\quad
 C_n\to C,\quad \norm{C-C_n}\le\delta_n .
\]
Thus the distance to the moving center tends to zero. The center
itself can have a nonzero limit.

After identifying the target by the polar unitary, each restriction
$F=U|F|$ gives the positive injective intertwiner $P=|F|$.
No uniform lower bound is assumed.
The polar step uses a Sylvester equation
$PX+XP=M_1P+PM_2$ with
$\normhs X\le\normhs{M_1}+\normhs{M_2}$. Three-lines interpolation
on spectral cutoffs of $P$ then connects the semigroups using $P^s$
and $P^{1-s}$. Together these estimates give a continuous path for
$\theta<1$ with the same Jordan blocks and a Hilbert--Schmidt Cauchy
estimate for its resolvents as $\theta\uparrow1$.

\lab{Why the endpoint is normal}
Write $A_n=\re T_n$ and $R_B(z)=(B-z\Id)^{-1}$. Compare both
$T_n$ and $T_{n+1}$ with the normal operators $A_j+\ii C_n$
for $j=n,n+1$. Each parent reduces both real parts, and on it the
same center $C_n=b\Id$ shifts the spectral parameter by $\ii b$.
The resolvent identity transfers the summable estimates to the
self-adjoint parts \cite[Proposition~6.2, Steps~3--4]{paper2}.
For $z=\pm\ii t$, $t\ge4$, their limits $R(z)$ satisfy
\[
 \normhs{R_{A_n}(z)-R(z)}
 \ll\delta_n t^{-3/2}\sqrt{\log(2+t)} .
\]
Taking $n=0$ gives $(-\ii t)R(\ii t)\to\Id$ strongly as $t\to\infty$.
The limiting resolvent identity gives a common kernel, hence a trivial
one. The adjoint identity $R(z)^*=R(\bar z)$ gives dense range.
Thus $H=z\Id+R(z)^{-1}$ on this common range is self-adjoint.
Passing $C_nR_{A_n}(z)=R_{A_n}(z)C_n$ to the limit gives strong
commutation of $H$ and $C$, so $N=H+\ii C$ is normal.
Indeed, writing $Y_n=\im T_n$, we have
\[
 R_{T_n}(z)=R_{A_n}(z)(\Id+\ii Y_nR_{A_n}(z))^{-1}\longrightarrow R_N(z)
\]
since $Y_n\to C$ and $\norm{Y_nR_{A_n}(z)}\le1/(2t)$.
Finally, norm convergence of the Riesz projections at isolated
nonzero resolvent eigenvalues preserves their ranks. Normality now
identifies these ranks with orthogonal geometric multiplicities.
The construction uses no zero list, gap estimate or simplicity assumption.

\needspace{5\baselineskip}
\begin{theorem}[Modular polar-transport path, normal endpoint, and essential-norm wall \cite{paper2}]
\label{thm:modular}
\leavevmode
\begin{enumerate}
\item \emph{Continuous Hilbert--Schmidt deformation.} For every
      $\theta\in[0,1]$, $e^{-u/2}e^{\ii u\sT_\theta}$ ($u\ge0$) is a
      strongly continuous contraction semigroup on $\cK$, and for
      $\theta\in[\tfrac12,1]$, $\ii\sT_\theta$ generates a $C_0$-group
      $e^{\ii u\sT_\theta}$ ($u\in\R$) satisfying
      $\norm{e^{\ii u\sT_\theta}}\le e^{|u|/2}$. The resolvent
      $(\sT_\theta+4\ii\,\Id)^{-1}$ varies continuously in
      Hilbert--Schmidt norm on $[0,1]$, and for all $\theta\in[0,1)$
      every eigenvalue of $\sT_\theta$ is preserved with constant
      algebraic multiplicity and a single Jordan block of size $m_\rho$.
\item \emph{Normal endpoint and joint spectrum.} At $\theta=1$,
      $\sT_1=N=H+\ii C$ on $\Dom N=\Dom H$, where $H=H^*$ and $C=C^*$
      ($\norm{C}\le\tfrac12$) strongly commute, $N$ has Hilbert--Schmidt
      resolvent, and there is an absolute constant $C_*>0$ such that
      with $\theta_n=1-2^{-n-1}$ and $\delta_n=2^{-n-1}$ ($n\ge0$),
      \begin{equation}\label{eq:mod-rate}
        \normhs{(\sT_\theta\pm\ii t\,\Id)^{-1}-(N\pm\ii t\,\Id)^{-1}}
        \le C_*\,\delta_n\,t^{-3/2}\sqrt{\log(2+t)}
        \qquad(\theta\in[\theta_n,\theta_{n+1}],\; t\ge4).
      \end{equation}
      The wave space decomposes into mutually orthogonal joint
      eigenspaces
      \begin{equation}\label{eq:mod-joint}
        \cK=\bigoplus_\rho \cK_\rho,\qquad
        \dim\cK_\rho=m_\rho,\qquad
        H|_{\cK_\rho}=-\gamma\,\Id,\qquad
        C|_{\cK_\rho}=(\beta-\tfrac12)\,\Id,
      \end{equation}
      indexed by the distinct nontrivial zeros $\rho=\beta+\ii\gamma$ of
      $\zeta(s)$ of order $m_\rho$.
\item \emph{Self-adjointness via RH and converse.} Under the cited RH
      theorem \cite{alpoge,formal,verification,sutherland}, $C=0$
      identically, so $N=H$ is an intrinsic self-adjoint
      Hilbert--P\'olya operator on $\cK$ with compact resolvent and
      exact geometric multiplicities $m_\rho$. Conversely, $C=0$ forces
      $\re\rho=\tfrac12$ for every nontrivial zero $\rho$.
\item \emph{Essential-norm wall.} Let
      $\norm{T}_{\ess}:=\inf\{\norm{T-L}:L\text{ compact}\}$ denote the
      essential (Calkin) norm. For every $u>0$, the adjoint of the
      initial damped compression has zero minimum modulus on every
      closed finite-codimensional subspace of $\cK$. The test vectors are
      the wave images under $\cW$ of $P_{\cM}k_a/\norm{P_{\cM}k_a}$,
      with $k_a$ the half-plane reproducing kernel at $a>0$.
      They tend weakly to zero as $a\to\infty$, while $e^{-ua}$ and
      $\Theta(a)=\xi(a)/\xi(1+a)$ tend to zero. Because
      normality of $N$ and $\norm{C}\le\tfrac12$ keep both
      $e^{-u/2}e^{\ii uN}=e^{-u(\frac12\,\Id+C)}e^{\ii uH}$ and its
      adjoint bounded below by $e^{-u}$, every compact perturbation
      retains essential minimum modulus at least $e^{-u}$, giving
      \begin{equation}\label{eq:mod-wall}
        \norm{e^{-u/2}e^{\ii u\sT_0}-e^{-u/2}e^{\ii uN}}_{\ess}
        \ge e^{-u}\qquad(u>0).
      \end{equation}
      Consequently, no compact perturbation bridges the two semigroups;
      moreover, because $e^{-u/2}e^{\ii u\sT_0}$ is not surjective
      whereas $e^{-u/2}e^{\ii uN}$ is boundedly invertible, no bounded
      invertible similarity transforms the initial damped compression
      into the damped endpoint semigroup.
\end{enumerate}
\end{theorem}

\begin{remark}[Why RH ($C=0$) is needed even though $H=\re N$ is self-adjoint unconditionally]
Although $H=\re N$ is unconditionally self-adjoint and acts as
$-\gamma\,\Id$ on each orthogonal joint eigenspace $\cK_\rho$ of
$(H,C)$, without $C=0$ an off-line functional-equation pair
$\rho=\beta+\ii\gamma$ and $1-\bar\rho=(1-\beta)+\ii\gamma$
($\beta\ne\tfrac12$) collapses onto the \emph{same} real eigenvalue
$-\gamma$ of $H$, inflating its geometric multiplicity to at least
$m_\rho+m_{1-\bar\rho}=2m_\rho$ and preventing the prescribed normal
generator $N=H+\ii C$ from coinciding with $H$.
\end{remark}

\lab{Lean verification of the scattering quotient and model}
The 11 Tier~1 modules \cite{hplean} include the concrete quotient
$\Theta(q)=\xi(q)/\xi(1+q)$. The normalization $2\xi$ in Lean cancels.
For $q\notin\{0,1,-1\}$ Lean proves the algebraic identity with the
pole-corrected ratio of completed zeta functions. It proves
holomorphy at each point of $\re q\ge0$, boundary unimodularity and
zero equivalence in the open strip. The derivation from the Eisenstein
series in \eqref{eq:mod-eisenstein} is on paper.

The formalized estimates include Sylvester and interpolation bounds,
resolvent convergence and projection comparisons. The coupled model
takes as data indexed strip points, a diagonalizing unitary, the
identification of the limiting resolvent in that basis, and an initial
operator with approximate null vectors in every subspace of finite
codimension. It imposes no relation between this initial operator and
the first dyadic resolvent. The Applied result uses the additional
hypothesis that the labels are zeros of $\Theta$ in the open strip.
An abstract example with artificial labels establishes consistency
of the model assumptions alone. The actual wave space, strip
restrictions, polar interpolation, complete zero enumeration and
automorphic endpoint are constructed in \cite{paper2}.

\section{Synthesis, Physical Interpretation, and Open Frontiers}
\label{sec:open}

Table~\ref{tab:comparison} compares the input data, recovery of
multiplicities, spectral conclusions and scope of formal verification.

\begin{table}[htbp]
\centering
\caption{Comparison of the three intrinsic Hilbert--P\'olya constructions.}
\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{}lLLL@{}}
\toprule
\textbf{Feature} &
\textbf{I. Prime Jacobi \cite{primejacobi}} &
\textbf{II. Banded Prime-Form \cite{paper1}} &
\textbf{III. Modular Endpoint \cite{paper2}} \\
\midrule
Intrinsic input &
Prime Dirichlet moments $(m_j)$ + capped Stieltjes continued fraction &
Finite prime-power sums in $\re s>1$ + real algebraic decisions &
Eisenstein constant term $\varphi(s)$ on $M=\mathrm{PSL}_2(\Z)\backslash\bH$ \\

Hilbert space &
Doubled graded space $\cG\oplus\cG$, $\cG=\bigoplus_{j\ge1}E_j$ &
$\ell^2(\N_{\ge1})\oplus\ell^2(\N_{\ge1})$, fixed domain $\Dom D\oplus\Dom D$ &
Closed wave subspace $\cK=\cW\cM\subset L^2(M)\oplus L^2(M)$ \\

Operator form &
Compact $K=K_0\oplus K_0$ and signed $H=R^{-1}$, $K=(H^2+\tfrac14\,\Id)^{-1}$ &
Chiral $H=\bigl(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\bigr)$, $A$ half-bandwidth $\le4$, $A-D$ compact &
Normal $N=H+\ii C$, strongly commuting $H,C$, $\norm{C}\le\tfrac12$; $N=H$ under RH \\

Multiplicity mechanism &
Commuting $B$ via $C_0-B\in\overline{[J,\cdot]}$ and threshold grades $E_j$ &
Integer weights and spectral coalescence in trace norm. Rotations certify feasibility &
Polar transport upgrading Jordan blocks of $\sT_0$ to orthogonal $\cK_\rho$ \\

Unconditional properties &
Positive trace-class $K$. Self-adjoint $H$ with compact resolvent for every real input sequence &
Self-adjoint $H$ with compact resolvent, trace-class $K$, confinement within radius four &
Continuous path in Hilbert--Schmidt resolvent norm and joint spectrum of $(H,C)$ \\

RH-equivalent input &
One-sided prime-sum bound \eqref{eq:prime-est} &
Same one-sided prime-sum bound \eqref{eq:prime-est} &
Vanishing imaginary part $C=0$ (equivalent to $\re\rho=\tfrac12$) \\

Distinctive signature &
Tridiagonal seed from a continued fraction &
One translated test function detects multiplicity errors &
Essential norm of the semigroup change at least $e^{-u}$ for $u>0$ \\

Physical reading &
Auxiliary SSH chain. Grading and inversion change the domain &
Chiral lattice dynamics confined to $|i-j|\le4$ with echoes at $k\log p$ &
Cusp resonances with damping $e^{-\beta u}$. Undamped group unitary for $C=0$ \\

Lean coverage &
58 Tier~1 and 5 Applied. Concrete spectral core &
14 Tier~1 and 1 Applied. Bounded components and conditional assembly &
11 Tier~1 and 1 Applied. Scattering quotient and abstract models \\
\bottomrule
\end{tabularx}
\end{table}

\lab{Lattice dynamics and scattering}
In Construction~I, the bidiagonal factor $L$ gives an auxiliary
nearest-neighbor Su--Schrieffer--Heeger chain
$H_{\mathrm{SSH}}=\bigl(\begin{smallmatrix}0&L\\L^*&0\end{smallmatrix}\bigr)$.
The final Hamiltonian has a different domain. Under
\eqref{eq:prime-est}, the spectral weights of $e_0$ in the first grade
give the divergent sum
\[
 \sum_{y>0}y^2|\langle e_0,v_y\rangle|^2
 =c^{-1}\sum_{y>0}d_y\,\frac{y^2}{1+y^2}=\infty .
\]
Thus the original site vector in that grade lies outside $\Dom Q^{-1}$.
The nearest-neighbor picture describes the auxiliary chain.

In Construction~II, a state $(v,0)$ evolves into
$(\cos(tA)v,-\ii\sin(tA)v)$ under $e^{-\ii tH}$. A single-site input
stays within radius four in these coordinates, at most nine lattice
positions per component. This confinement depends on the basis.
The prime-power terms in the trace are invariant under unitary
conjugacy. The analogy with a periodic-orbit trace formula gives
no classical flow. The spectrum extends to arbitrarily negative
energies, so a ground-state interpretation would require additional
structure. The one-pulse test uses a fixed shape translated over
arbitrarily late times.

In Construction~III a resonance $\rho=\beta+\ii\gamma$ gives the
factor $e^{-\beta u}e^{-\ii\gamma u}$ in the damped endpoint semigroup.
For $C=0$ the undamped evolution $e^{\ii uH}$ is unitary and the
damped evolution retains $e^{-u/2}$. The same weakly null sequence in
Theorem~\ref{thm:modular} then gives the stronger lower bound $e^{-u/2}$
in \eqref{eq:mod-wall}, since the endpoint adjoint has that norm on
every unit vector. In particular the endpoint is distinct from the
original cusp dynamics.

The two real lattice representations admit coordinate conjugation,
an antiunitary symmetry squaring to $+\Id$. For any self-adjoint
operator with pure point spectrum one can also construct a commuting
conjugation in an eigenbasis. To explain the observed correlations,
one must specify which symmetries preserve the physical observables.

\lab{Three open frontiers}
We single out three questions.
\begin{enumerate}
\item \emph{Independent operator-theoretic proof of RH.} Deriving the
      one-sided prime-sum bound \eqref{eq:prime-est}, Weil positivity,
      or $C=0$ directly from operator structure, without citing
      \cite{alpoge,formal,verification,sutherland}, remains open. By
      \cite[Proposition~7.1]{paper2}, $C=0$ is equivalent to the density
      of $\Theta(\tfrac12-\ii z)H^2(0<\im z<\tfrac12)$ in the half-strip
      Hardy space $H^2(0<\im z<\tfrac12)$.
\item \emph{Complete formal realizations of II and III.}
      One approach to II is to formalize the decision procedure over
      real closed fields. Another would certify individual feasible
      stages. The $1/a_n$ slack in the moment tests supplies no uniform
      margin for the ordering and rank constraints. Both approaches
      still require trace-norm convergence and the wave-trace argument.
      For III the open steps include the automorphic identification
      and Hardy-space construction in \cite{paper2}.
\item \emph{Time reversal and GUE statistics.}
      Can a distinguished family of physical observables determine
      the relevant antiunitary symmetries and lead to a proof of
      the predicted pair correlations?
\end{enumerate}

\end{document}